\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The sharp three-point Sylvester inequality for planar subprisms},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert_2}

\title{The sharp three-point Sylvester inequality\\for planar subprisms}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We maximize the probability that three independent uniform points in a
planar convex set and the endpoints of its floor are in convex position.
The set has area one, contains the unit horizontal segment as floor and
lies in the vertical strip above it. The unique maximizing roof is
positive, symmetric, smooth and strictly concave. We characterize it by
a shooting problem and prove that the probability deficit controls the
squared $L^2$ distance to this roof with constant $1/400$. The maximum
lies strictly between $0.1417923157813867870$ and $0.1417923157813867872$.
In particular, the square fails to maximize the probability, disproving
the proposed upper bound of Marckert and Morin for three points.
The proof uses a cubic formula for the probability and a uniform
estimate for its second variation obtained from triangular roofs.
\end{abstract}

\section{Introduction}

Fix the segment joining $A=(0,0)$ to $B_0=(1,0)$ as the floor of a
planar convex body of area one. Choose $n$ points independently and
uniformly in the body. What shape makes it most likely that the points
and the two ends of the floor are all vertices of their convex hull?
Among bodies contained in the vertical strip above the floor, the square
is a maximizer for two points. For three points one can increase the
probability by raising the midpoint of the top edge of the square and
lowering its ends by the same small amount. We determine the maximizing
shape in this case.

More precisely, let $\F$ be the set of continuous, nonnegative, concave
functions on $[0,1]$ with integral one. For $f\in\F$ write
\[
 K_f=\{(x,y)\in\R^2:0\le x\le1,\ 0\le y\le f(x)\},
\]
and denote the probability above for $K_f$ by $Q_n(f)$. These sets are
exactly the planar \emph{subprisms} with the given floor in the terminology
of Marckert and Morin~\cite{MarckertMorin}. Indeed, in a compact convex
set containing the floor and contained in $[0,1]\times[0,\infty)$, each
vertical section over $[0,1]$ is a closed interval starting at zero.
Its upper endpoint is concave as a function of $x$, hence continuous in
the interior. At the endpoints compactness gives upper semicontinuity,
and the chord between the endpoint heights gives lower semicontinuity.
The area condition now gives the normalization. Conversely, each $K_f$
has these properties. In fact $\max f\le2$, by considering the triangle
spanned by the floor and a highest point.

Marckert and Morin~\cite[Theorem~1.5]{MarckertMorin} proved the sharp
two-point bounds for subprisms in every dimension. In the plane the
triangle and the square give the lower and upper bounds $1/3$ and $1/2$.
The upper bound has a simple quantitative form. Each sample $(x,y)$
spans a triangle of area $y/2$ with the floor, and convex position
fails precisely when one sample lies in the triangle of the other,
up to a null set. The two events are almost surely disjoint. Thus
\[
 Q_2(f)=1-2\int_0^1\int_0^{f(x)}\frac y2\dd y\dd x
       =\frac12-\frac12\norm{f-1}^2 ,
\]
where $\norm{\cdot}$ is the $L^2[0,1]$ norm.

Marckert and Morin's Conjecture~1.8 in \cite{MarckertMorin}
proposes the same two extremal shapes for every
$n\ge3$ in the larger class of planar compact convex sets with the
given floor, which may extend beyond the strip. Their recursive
decomposition for planar roofs yields, in particular, the square formula
\cite[Theorem~3.1 and Proposition~3.4]{MarckertMorin}
\[
 Q_n(1)=\frac{1}{n!(n+1)!}\binom{2n}{n}.
\]
Thus the proposed upper bound for $n=3$ is $5/36$. Already the roof
$f(x)=(6-2|2x-1|)/5$ gives $5/36+1/500$, as we show in
Corollary~\ref{cor:square}. This disproves the upper bound even within
the subprism class. Our sharp bound below concerns this class only.

\subsection{The maximum and its stability}

Write $C_3=\sup_{f\in\F}Q_3(f)$. To describe the extremizer we use
the distance from the centre in units of half the floor length, and
normalize the central height to one before imposing the area constraint.
For $1.97\le b\le2.16$ consider the initial value problem
\begin{equation}\label{eq:ode}
 \begin{aligned}
  u'&=-v,\\
  wv'&=u^2+2suv-(2-s^2)v^2,\\
  w'&=-su+(2-s^2)v,\\
  (u,v,w)(0)&=(1,0,b)
 \end{aligned}
 \qquad (0\le s\le1)
\end{equation}
with the additional condition
\begin{equation}\label{eq:shoot}
 b+2=3\int_0^1(1+s)u(s)\dd s.
\end{equation}
All finite decimals in the paper denote exact rational numbers.

\begin{theorem}\label{thm:main}
There is exactly one $b\in[1.97,2.16]$ for which the solution of
\eqref{eq:ode} satisfies \eqref{eq:shoot}. For this solution let
$I=\int_0^1u(s)\dd s$. The unique maximizer of $Q_3$ on $\F$ is
\begin{equation}\label{eq:roof}
 f_*(x)=\frac{u(|2x-1|)}{I}.
\end{equation}
It is positive, symmetric about $1/2$ and smooth on $[0,1]$, with
$f_*''<0$ throughout. For every $g\in\F$,
\begin{equation}\label{eq:stability}
 Q_3(g)\le C_3-\frac{1}{400}\norm{g-f_*}^2.
\end{equation}
Equality holds only for $g=f_*$. The sharp constant is
\begin{equation}\label{eq:value}
 C_3=Q_3(f_*)=1-\frac{1+b}{6I^2}
                -\frac{1}{4I^2}\int_0^1u(s)^2\dd s
\end{equation}
and satisfies
\[
 0.1417923157813867870<C_3<0.1417923157813867872.
\]
\end{theorem}

\subsection{The comparison argument}

The main difficulty is to compare a smooth symmetric candidate with
arbitrary concave roofs, including those that vanish at an endpoint.
In Section~\ref{sec:cubic} we extend $Q_3$ to a functional $P$ on
$C[0,1]$ for which $P-1$ is a homogeneous cubic. For a candidate $p$
and a competitor $g$, set $h=g-p$. The cubic expansion gives
\[
 P(g)-P(p)-DP(p)[h]=\tfrac16D^2P(2p+g)[h,h].
\]
The factor two on $p$ allows us to exploit a lower bound at the
candidate alone. Indeed, the local part of the negative second
variation has a nonnegative weight for every roof, but that weight
can vanish at the peak of a triangle. For the integral part, the constraint
$\int h=0$ allows us to subtract both row and column means from the
kernel. We compute its resulting $L^2$ norm on triangular roofs, which
generate the whole class by convex combinations and uniform limits.

The comparison obtained in Section~\ref{sec:comparison} makes it
sufficient to construct one stationary roof with a suitable lower
bound on the weight. In Section~\ref{sec:shooting} we derive
\eqref{eq:ode}--\eqref{eq:shoot} from this requirement and prove
existence by elementary differential inequalities. The global
comparison then gives uniqueness of the shooting parameter as well
as stability. Finally, in Section~\ref{sec:certificate}, we apply the
same comparison at a rational polynomial. The error in the value is
bounded by the square of a first variation residual, so the enclosure
of $C_3$ requires no numerical integration of \eqref{eq:ode}.

\section{A cubic formula for the probability}\label{sec:cubic}

Single integrals without limits are over $[0,1]$. Define
\[
 a(x)=\frac1{12}+\frac{x(1-x)}3,\qquad
 (Bf)(x)=\int_0^x(1-y)f(y)\dd y+\int_x^1 yf(y)\dd y.
\]
Interchanging the order of integration gives the adjoint
\[
 (B^*r)(x)=x\int_0^x r(y)\dd y+(1-x)\int_x^1 r(y)\dd y.
\]
Both operators commute with reflection about $1/2$.

\begin{proposition}\label{prop:cubic}
For $f\in\F$ one has
\begin{equation}\label{eq:cubic}
 Q_3(f)=P(f),\qquad
 P(f)=1+\int af^3-\frac32\int f^2 Bf .
\end{equation}
\end{proposition}

\begin{proof}
We count nonvertices by conditioning on the other points, as in
Efron's relation between expected missing area and vertex counts
\cite{Efron1965}. Almost surely the samples lie in the interior, the
five abscissae are distinct and no three points are collinear. These
claims follow from absolute continuity, conditioning on the other
points for each possible collinearity. The floor endpoints are
vertices, and at least one sample is a vertex. Thus the number $N$ of
sampled nonvertices takes values in $\{0,1,2\}$, giving
\[
 Q_3(f)=1-\E N+\Pr(N=2).
\]
Let $H$ be the expected area of the hull of two samples and the floor.
A sample is a nonvertex precisely when it belongs to the hull of the
other four points. This hull lies in $K_f$, which has area one, so
$\E N=3H$. If $N=2$, the unique sampled vertex $(x,y)$ spans a triangle
of area $y/2$ with the floor, containing the two other samples.
Consequently
\[
 \Pr(N=2)=3\int_0^1\int_0^{f(x)}(y/2)^2\dd y\dd x
          =\frac14\int f^3.
\]

To find $H$, order the two samples as $(x,y),(z,r)$ with $x<z$.
The polygon obtained by joining $A,(x,y),(z,r),B_0,A$ in order has
area $(zy+(1-x)r)/2$. The left sample lies below the segment from
$A$ to the right sample when $zy<xr$. The right sample lies below
the segment from the left sample to $B_0$ when $(1-x)r<(1-z)y$.
The two inequalities are incompatible since $x(1-z)<z(1-x)$. In the
first case the hull has area $r/2$, in the second $y/2$, and otherwise
the successive slopes of the upper edges are decreasing. Hence twice
the hull area is
\[
 zy+(1-x)r+(xr-zy)_++\big((1-z)y-(1-x)r\big)_+,
\]
where $d_+=\max(d,0)$. The density factor two from ordering cancels
the factor $1/2$ for the area. The first two terms contribute
\[
 \frac12\int_{x<z}
 \big[zf(x)^2f(z)+(1-x)f(x)f(z)^2\big]\dd x\dd z
 =\frac12\int f^2 Bf .
\]
Here and below the region of integration is $0<x<z<1$.

The chord inequalities $f(x)\ge xf(z)/z$ and
$f(z)\ge(1-z)f(x)/(1-x)$ ensure that the positive parts can be
integrated up to their respective zeros. Integrating the first in $y$
gives $x^2r^2/(2z)$, and integrating the second in $r$ gives
$(1-z)^2y^2/(2(1-x))$. Their combined contribution is therefore
\[
 \int_{x<z}\left[\frac{x^2 f(z)^3}{6z}
       +\frac{(1-z)^2 f(x)^3}{6(1-x)}\right]\dd x\dd z
 =\int_0^1\frac{x^2+(1-x)^2}{18}f(x)^3\dd x .
\]
Substituting in $1-3H+\tfrac14\int f^3$ proves \eqref{eq:cubic}, since
$1/4-[x^2+(1-x)^2]/6=a(x)$.
\end{proof}

\begin{corollary}\label{cor:square}
For $0\le t\le2$, the roof $f_t(x)=1+t(1/2-|2x-1|)$ belongs to
$\F$ and satisfies
\[
 Q_3(f_t)=\frac5{36}+\frac{t}{48}-\frac{t^2}{24}+\frac{t^3}{192}.
\]
In particular the square is not a local maximizer in the uniform
norm, and $Q_3(f_{2/5})=5/36+1/500$.
\end{corollary}

\begin{proof}
Put $s=|2x-1|$ and $p(s)=1+t/2-ts$. The two halves of the interval
together give $\int f_t=\int p=1$, and the minimum height is $1-t/2$.
Concavity follows from $t\ge0$. Since $(Bf_t)'=(1-2x)f_t$ and
$(Bf_t)(1)=1/2$ by symmetry,
\[
 (Bf_t)(x)=\frac12+\frac12\int_s^1 r p(r)\dd r
 =\frac12+\frac{1+t/2}{4}(1-s^2)-\frac{t}{6}(1-s^3).
\]
In Proposition~\ref{prop:cubic} use $a=(2-s^2)/12$ and integrate each power
$s^j$ as $1/(j+1)$. This gives the displayed polynomial, whose
derivative at zero is positive.
\end{proof}

\section{A global comparison for concave roofs}\label{sec:comparison}

Use the right-hand side of \eqref{eq:cubic} to define $P$ on $C[0,1]$.
For $p\in C[0,1]$ set
\begin{equation}\label{eq:mG}
 m_p=Bp-2ap,\qquad G_p=2ap^2-2pBp-B^*(p^2).
\end{equation}
Expansion of $P(p+\lambda h)$ and adjointness give
\begin{align}
 DP(p)[h]&=\frac32\int G_p h,\label{eq:first}\\
 D^2P(p)[h,h]&=-3\left(\int m_p h^2+2\int p h Bh\right).
 \label{eq:second}
\end{align}
In particular $DP(p)[p]=3(P(p)-1)$ gives
\begin{equation}\label{eq:euler}
 P(p)=1+\frac12\int pG_p .
\end{equation}

\begin{proposition}\label{prop:compare}
Suppose $p\in\F$ and $m_p\ge\mu$ on $[0,1]$. For every $g\in\F$,
writing $h=g-p$, one has
\begin{equation}\label{eq:compare}
 P(g)\le P(p)+\frac32\int G_p h
          -\frac{2\mu-3\kappa}{2}\norm{h}^2,
 \qquad \kappa=\frac{43}{200}.
\end{equation}
\end{proposition}

In particular, a roof for which $G_p$ is constant and $m_p>3\kappa/2$
everywhere is the unique maximizer. The estimate will also apply when
$G_p$ is only approximately constant.

\subsection{Centring the kernel}

The kernel $K$ of $B$ has $K(x,y)=1-y$ for $y<x$ and $K(x,y)=y$
for $y>x$. Set $K(x,x)=1/2$. Symmetrize the kernel of the quadratic
form in \eqref{eq:second} by putting
\[
 A_p(x,y)=p(x)K(x,y)+p(y)K(y,x).
\]
Write $R_p(x)=\int_0^1 A_p(x,y)\dd y$, $E_p=\int R_p$, and define
\[
 D_p(x,y)=A_p(x,y)-R_p(x)-R_p(y)+E_p .
\]
For $\int h=0$ the last three terms integrate to zero against
$h(x)h(y)$. Thus, with $\norm{\cdot}$ denoting the $L^2$ norm on the
interval or the square as appropriate,
\begin{equation}\label{eq:centred}
 \left|2\int p h Bh\right|
 =\left|\iint D_p(x,y)h(x)h(y)\dd x\dd y\right|
 \le \norm{D_p}\norm{h}^2 .
\end{equation}

\begin{lemma}\label{lem:tent}
For every $p\in\F$,
\begin{equation}\label{eq:uniform}
 m_p(x)\ge0\quad(0\le x\le1),\qquad
 \norm{D_p}\le\sqrt{\frac{11}{240}}<\frac{43}{200}.
\end{equation}
\end{lemma}

\begin{proof}
For $0<t<1$ let $T_t$ be linear on either side of $t$ with values
$0,2,0$ at $0,t,1$, respectively. Set $T_0(x)=2(1-x)$ and $T_1(x)=2x$.
These are precisely the roofs of the area-one triangles with the given
base and third vertex in the strip.

\smallskip
\noindent\emph{Reduction to triangles.}
Every $p\in\F$ is a uniform limit of convex combinations of the $T_t$.
Indeed, take piecewise linear interpolants on uniform meshes and
normalize by their integrals. These integrals tend to one and the
normalized interpolants converge uniformly to $p$. If $\ell$ is such
an interpolant and $d_t$ is its drop in slope at an interior knot $t$,
then
\[
 \ell=\frac{\ell(0)}2T_0+\frac{\ell(1)}2T_1+
       \sum_t\frac{t(1-t)d_t}{2}T_t .
\]
The two sides have the same slope drops since the drop for $T_t$ is
$2/[t(1-t)]$. Their difference is affine and vanishes at both ends.
Concavity gives nonnegative coefficients, and integration shows that
they sum to one. Both maps $p\mapsto m_p$ and $p\mapsto D_p$ are
linear and continuous in the required norms. In fact $0\le K\le1$
and $2a\le1/3$ give
\[
 \|m_p\|_\infty\le\tfrac43\|p\|_\infty,\qquad
 \norm{D_p}\le4\|A_p\|_\infty\le8\|p\|_\infty .
\]
It therefore suffices to prove \eqref{eq:uniform} for each $T_t$.

\smallskip
\noindent\emph{The local weight.}
For $0<t<1$, direct integration gives
\[
 (BT_t)(t)=t-\tfrac23t^2+(1-t)-\tfrac23(1-t)^2=4a(t).
\]
Thus $m_{T_t}(t)=0$. Wherever $p$ is differentiable,
\begin{equation}\label{eq:mprime}
 m_p'=\tfrac13(1-2x)p-2ap',
\end{equation}
since $(Bp)'=(1-2x)p$. Substitution on the left branch and reflection
on the right give
\[
 m_{T_t}'(x)=
 \begin{cases}
  -(1+2x)/(3t),& x<t,\\
  (3-2x)/(3(1-t)),&x>t .
 \end{cases}
\]
This proves nonnegativity. For $T_0$ we have
$m_{T_0}(0)=\int_0^1 2y(1-y)\dd y-1/3=0$, and the right branch
formula holds with $t=0$. Reflection covers $T_1$.

\smallskip
\noindent\emph{The integral term.}
Take $0<t<1$, put $\rho=t(1-t)$ and omit the subscript $T_t$.
Expanding the square and using the definition of the row mean gives
\begin{equation}\label{eq:variance}
 \norm{D}^2=\iint A^2-2\int R^2+E^2 .
\end{equation}
On $x,y<t$ one has $A(x,y)=2\max(x,y)/t$, and on $x,y>t$ one has
$A(x,y)=2(1-\min(x,y))/(1-t)$. On the rectangle $x<t<y$ set
$r=x/t$ and $q=(1-y)/(1-t)$. There
\[
 A(x,y)=2(r+q-rq)=2[1-(1-r)(1-q)].
\]
The remaining rectangle follows by transposition.

For $x=tr$, the contributions to $R(x)$ from $y<t$ and $y>t$ are
$t(1+r^2)$ and $(1-t)(1+r)$, respectively. If
$L_d(r)=1+(1-d)r+dr^2$, this and reflection give
\[
 R(tr)=L_t(r),\qquad R(1-(1-t)r)=L_{1-t}(r)
 \qquad (0\le r\le1).
\]
Using $\int L_d=3/2-d/6$ and
$\int L_d^2=7/3-d/2+d^2/30$ yields
\begin{align*}
 E&=t\int L_t+(1-t)\int L_{1-t}=\frac{4+\rho}{3},\\
 \int R^2&=t\int L_t^2+(1-t)\int L_{1-t}^2
          =\frac{56+27\rho}{30}.
\end{align*}
The two squares contribute $2t^2+2(1-t)^2$ to $\iint A^2$, since
the mean of $\max(x,y)^2$ on the unit square is $2\int_0^1 y^3\dd y=1/2$.
On each rectangle the mean of $A^2$ is $4(1-2/4+1/9)=22/9$.
Hence
\[
 \iint A^2=2t^2+2(1-t)^2+\frac{44}{9}\rho
          =2+\frac89\rho .
\]
The moment formulas extend to $t=0,1$ by bounded convergence, since
the tents converge almost everywhere to the corresponding endpoint
tent and are bounded by two. Substitution in \eqref{eq:variance} gives
\[
 \norm{D_{T_t}}^2=\frac{2-\rho+5\rho^2}{45}\le\frac{11}{240}.
\]
The quadratic is convex on $[0,1/4]$ and takes its larger endpoint
value at $1/4$. The reduction to triangles proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compare}]
The second derivative in \eqref{eq:second} is linear in its base point.
Taylor's formula with integral remainder therefore gives
\begin{align*}
 P(g)-P(p)-DP(p)[h]
 &=\int_0^1(1-r)D^2P((1-r)p+rg)[h,h]\dd r\\
 &=\tfrac16 D^2P(2p+g)[h,h].
\end{align*}
By Lemma~\ref{lem:tent},
\[
 m_{2p+g}=2m_p+m_g\ge2\mu,\qquad
 \norm{D_{2p+g}}\le2\norm{D_p}+\norm{D_g}\le3\kappa .
\]
Since $\int h=0$, apply \eqref{eq:centred} with base point $2p+g$
in \eqref{eq:second} and use \eqref{eq:first}. This gives
\eqref{eq:compare}.
\end{proof}

\section{Construction of the stationary roof}\label{sec:shooting}

\subsection{From the first variation to the shooting condition}

We seek a symmetric solution of $G_p=\mathrm{constant}$. This is a
sufficient stationarity condition against all perturbations of mean
zero by \eqref{eq:first}. Since $G_{\lambda p}=\lambda^2G_p$, we can
prescribe $p(1/2)=1$ and rescale later.

For $p\in C^2[0,1]$ one has
\[
 (B^*(p^2))'(x)=\int_0^x p^2-\int_x^1 p^2+(2x-1)p(x)^2 .
\]
Differentiating \eqref{eq:mG}, then using \eqref{eq:mprime}, gives
\begin{align}
 G_p'&=-2m_p p'-\tfrac13(1-2x)p^2-\int_0^x p^2+\int_x^1 p^2,
 \notag\\
 G_p''&=-2m_p p''+4a(p')^2
            -\tfrac43\big[(1-2x)pp'+p^2\big].
 \label{eq:Gsecond}
\end{align}
For symmetric $p$, the function $G_p$ is symmetric as well. Hence
$G_p''=0$ suffices for constancy.

On the right half put $s=2x-1$, $u(s)=p(x)$, $v(s)=-u'(s)$ and
$w(s)=6m_p(x)$. Since $a(x)=(2-s^2)/12$, equations
\eqref{eq:mprime} and \eqref{eq:Gsecond} become
\begin{align}
 w'(s)&=-su+(2-s^2)v,\label{eq:wprime}\\
 \tfrac34 G_p''(x)&=wv'+(2-s^2)v^2-2suv-u^2 .
 \label{eq:residual}
\end{align}
Thus $G_p''=0$ gives precisely the differential equations in
\eqref{eq:ode}. Symmetry gives $v(0)=0$ and
\[
 (Bp)(1/2)=2\int_{1/2}^1 yp(y)\dd y
          =\frac12\int_0^1(1+s)u(s)\dd s .
\]
As $p(1/2)=1$, the identity $b=6m_p(1/2)$ is exactly
\eqref{eq:shoot}. This condition recovers the integration constant
lost in passing from $m_p$ to its derivative.

\subsection{Uniform bounds and existence}

\begin{lemma}\label{lem:shoot}
For every $b\in[1.97,2.16]$ the solution of \eqref{eq:ode} exists
uniquely on $[0,1]$. It satisfies
\begin{equation}\label{eq:barriers}
 \begin{aligned}
  0.4s&\le v(s)\le0.6s,\\
  1-0.3s^2&\le u(s)\le1-0.2s^2,\\
  1.82&\le w(s)\le2.2,\qquad v'(s)>0 .
 \end{aligned}
\end{equation}
At least one such $b$ satisfies \eqref{eq:shoot}.
\end{lemma}

\begin{proof}
The vector field is smooth for $w>0$. Local existence and uniqueness
hold there, and $v'(0)=1/b$ lies strictly between $0.4$ and $0.6$.
Thus $0.4s<v(s)<0.6s$ for small positive $s$.

On any initial subinterval of $[0,1]$ where the weak bounds on $v$
hold, integration of $u'=-v$ gives the asserted bounds on $u$.
Consequently
\[
 -s(1-0.2s^2)+(2-s^2)0.4s
 \le w'(s)\le
 -s(1-0.3s^2)+(2-s^2)0.6s .
\]
With $z=s^2$ this gives
\[
 b-0.1z-0.05z^2\le w(s)\le b+0.1z-0.075z^2 .
\]
The lower polynomial is at least $1.82$, and the upper is at most
$2.16+1/30<2.2$.

To improve the assumed bounds on $v$, differentiate the product $wv$.
The terms in $v^2$ cancel, giving
\[
 (wv)'=u^2+suv=u^2-\tfrac{s}{2}(u^2)',\qquad
 w(s)v(s)=\tfrac32\int_0^s u(r)^2\dd r-\tfrac{s}{2}u(s)^2 .
\]
For a lower bound insert $1-0.3r^2$ for $u(r)$ under the integral
and $1-0.2s^2$ for $u(s)$ in the subtracted term. Reversing the
choices gives the upper bound. Using
\[
 \frac1s\int_0^s(1-cr^2)^2\dd r=1-\frac{2c}{3}z+\frac{c^2}{5}z^2
\]
for $s>0$, we obtain
\[
 1-0.1z+0.007z^2\le\frac{w(s)v(s)}s
                  \le1+0.1z-0.033z^2 .
\]
On $0\le z\le1$ the left polynomial is at least $0.9$ and the right
one is at most $1.067$. It follows that
\[
 0.4<\frac{0.9}{2.2}\le\frac{v(s)}s\le\frac{1.067}{1.82}<0.6 .
\]
This rules out a first contact with either barrier at positive $s$.
The estimates keep the solution in a compact subset of $w>0$, so the
continuation theorem extends it through $s=1$. Finally $2su\ge1.4s$
and $(2-s^2)v\le1.2s$. Thus
\[
 wv'=u^2+v[2su-(2-s^2)v]>0 .
\]

Write $u_b$ for the first component of the solution. By continuous
dependence on the initial data,
\[
 \Phi(b)=3\int_0^1(1+s)u_b(s)\dd s-2
\]
is continuous. The bounds on $u_b$ and $\int_0^1(1+s)s^2\dd s=7/12$
imply
\[
 1.975=2.5-3(0.3)\frac7{12}\le\Phi(b)
       \le2.5-3(0.2)\frac7{12}=2.15 .
\]
Hence $\Phi(b)-b$ is positive at $1.97$ and negative at $2.16$.
The intermediate value theorem gives a solution of \eqref{eq:shoot}.
\end{proof}

\subsection{Global optimality and uniqueness}

\begin{proof}[Proof of Theorem~\ref{thm:main} up to the numerical bounds]
Take any root given by Lemma~\ref{lem:shoot}. Extend $u,w$ evenly and
$v$ oddly to $[-1,1]$. The system is invariant under
\[
 (u(s),v(s),w(s))\longmapsto (u(-s),-v(-s),w(-s)).
\]
The extensions agree with the local solution through zero by uniqueness,
since $v(0)=0$. They are smooth, and $w>0$ permits local continuation
at both endpoints. Put $F(x)=u(2x-1)$ using this extension. By
\eqref{eq:barriers}, $F>0$ and $F''(x)=-4v'(2x-1)<0$. Since
$\int F=I$, the roof $f_*=F/I$ in \eqref{eq:roof} belongs to $\F$.

By \eqref{eq:mprime}, the derivative of $6m_F((1+s)/2)$ with respect
to $s$ equals the right-hand side of \eqref{eq:wprime}. At $s=0$,
condition \eqref{eq:shoot} gives
\[
 6m_F(1/2)=3\int_0^1(1+s)u(s)\dd s-2=b=w(0).
\]
Equality of the derivatives and reflection now yield
\begin{equation}\label{eq:weight}
 6m_F(x)=w(2x-1),\qquad
 m_{f_*}(x)\ge\frac{1.82}{6(14/15)}=\frac{13}{40},
\end{equation}
where $I\le\int_0^1(1-0.2s^2)\dd s=14/15$. We may therefore apply
\eqref{eq:residual} to $F$. Its right-hand side vanishes by
\eqref{eq:ode}, so $G_F$ is affine and symmetric, hence constant.
It follows that $G_{f_*}=G_F/I^2$ is constant.

For every $g\in\F$ the linear term in \eqref{eq:compare} at $p=f_*$
vanishes. In view of \eqref{eq:weight},
\[
 2\cdot\frac{13}{40}-3\cdot\frac{43}{200}=\frac1{200}.
\]
Thus $Q_3(g)\le Q_3(f_*)-\norm{g-f_*}^2/400$, proving optimality
and \eqref{eq:stability}. Any other maximizer agrees with $f_*$
almost everywhere and hence everywhere by continuity. In fact equality
in \eqref{eq:stability} itself requires $g=f_*$, since the kernel
bound in Lemma~\ref{lem:tent} is strictly smaller than $\kappa$.

Every root in the prescribed interval produces a maximizing roof.
This roof determines $F=f_*/f_*(1/2)$ and then $b=6m_F(1/2)$, proving
uniqueness of the parameter. Finally \eqref{eq:euler} and constancy of
$G_F$ give
\[
 C_3=1+\frac{G_F(1/2)}{2I^2}.
\]
At the centre, $2a(1/2)=1/3$, $(BF)(1/2)=(b+2)/6$ and
$(B^*(F^2))(1/2)=\tfrac12\int_0^1 u(s)^2\dd s$. Substituting these
values in \eqref{eq:mG} gives \eqref{eq:value}.
\end{proof}

\section{A rational enclosure of the maximum}\label{sec:certificate}

The comparison in Proposition~\ref{prop:compare} also controls the
error in the value at a trial roof $q$. Put
\[
 V=\int\left(G_q-\int G_q\right)^2 .
\]
If $q\in\F$ and $m_q\ge9/25$, then $2(9/25)-3\kappa=3/40$.
Since $\int(g-q)=0$, we may subtract the mean of $G_q$ in
\eqref{eq:compare}. Cauchy--Schwarz and completion of the square,
with $r=\norm{g-q}$, give
\[
 P(g)-P(q)\le\tfrac32\sqrt V\,r-\tfrac3{80}r^2
           =15V-\tfrac3{80}(r-20\sqrt V)^2 .
\]
In particular,
\begin{equation}\label{eq:error}
 P(q)\le C_3\le P(q)+15V .
\end{equation}
This estimate reduces both bounds on $C_3$ to polynomial integration.

\subsection{Choice of polynomial}

Put $z=(2x-1)^2$ and $q(x)=\sum_{j=0}^6 c_j z^j$, where
\begin{align*}
 10^{10}(c_1,c_2,c_3)&=(-2619467570,-11592441,-14723067),\\
 10^{10}(c_4,c_5,c_6)&=(-19136,-289736,-30750),\\
 c_0&=1-\sum_{j=1}^6\frac{c_j}{2j+1}.
\end{align*}
Since $\int z^j=1/(2j+1)$, the integral of $q$ is one.
All the nonconstant coefficients are negative, so $q''<0$ by the
term with $j=1$ and $q\ge\sum_{j=0}^6 c_j>4/5$. Hence $q\in\F$.

For a polynomial $p=\sum_j p_j z^j$ set $M(p)=\sum_j p_j/(2j+1)$.
The operators in \eqref{eq:mG} act on these polynomials by
\begin{equation}\label{eq:operators}
 \begin{aligned}
 Bp&=\frac{M(p)}2+\sum_j p_j\frac{1-z^{j+1}}{4j+4},\\
 B^*p&=\frac{M(p)}2+\sum_j p_j\frac{z^{j+1}}{4j+2}.
 \end{aligned}
\end{equation}
Indeed $(Bp)(1)=M(p)/2$ by symmetry, so the first identity follows
by integrating $(Bp)'=(1-2x)p$. For the second, insert
\[
 \int_0^x p(y)\dd y=\frac{M(p)}2+
 \frac12\sum_j p_j\frac{(2x-1)^{2j+1}}{2j+1}
\]
in the formula for $B^*$.

\subsection{Exact comparisons}

Write $d=(2-z)/6$, $m=Bq-dq=\sum_j m_jz^j$ and
$G=dq^2-2qBq-B^*(q^2)$. These are $2a$, $m_q$ and $G_q$,
respectively. Let $L=m_0+\sum_{j\ge1}\min(m_j,0)$ and
$N_0=1417923157813867870$. Substitution in \eqref{eq:operators}
and multiplication of coefficients give
\begin{equation}\label{eq:checks}
 \begin{aligned}
 L&=\frac{391788765657769}{1081080000000000}>\frac9{25},\\
 0&\le 10^{21}M\big((G-M(G))^2\big)<6,\\
 N_0&<10^{19}\big(1+M(qG)/2\big)<N_0+1 .
 \end{aligned}
\end{equation}
Appendix~\ref{sec:code} gives the full rational calculation.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Since $0\le z\le1$, we have $m_q\ge L>9/25$. The second and third
lines of \eqref{eq:checks} bound $10^{21}V$ and $10^{19}P(q)$,
respectively, by \eqref{eq:euler}. In particular
$10^{19}\cdot15V<9/10$. Applying \eqref{eq:error} gives
\[
 N_0<10^{19}C_3<N_0+1+\frac9{10}<N_0+2,
\]
which is the stated enclosure.
\end{proof}

The same polynomial also approximates the maximizing roof itself.
Indeed, \eqref{eq:stability} and \eqref{eq:error} give
\[
 \norm{q-f_*}^2\le400\big(C_3-P(q)\big)\le6000V
                  <36\cdot10^{-18}.
\]

\appendix
\section{Verification of the rational bounds}\label{sec:code}

The following Python code reproduces the three comparisons in
\eqref{eq:checks} using rational arithmetic. Lists are in ascending
powers of $z$, and addition pads the shorter lists with zeros.

\begingroup
\small
\begin{verbatim}
from fractions import Fraction as F
from itertools import zip_longest

def add(*ps):
    return [sum(row) for row in zip_longest(*ps, fillvalue=F(0))]

def mul(p, q):
    r = [F(0)] * (len(p) + len(q) - 1)
    for i, a in enumerate(p):
        for j, b in enumerate(q):
            r[i+j] += a*b
    return r

def M(p):
    return sum(a/(2*i+1) for i, a in enumerate(p))

def B(p):
    t = [a/(4*i+4) for i, a in enumerate(p)]
    return [M(p)/2 + sum(t)] + [-a for a in t]

def adj(p):
    return [M(p)/2] + [a/(4*i+2) for i, a in enumerate(p)]

c = [-2619467570, -11592441, -14723067, -19136, -289736, -30750]
q = [F(0)] + [F(a, 10**10) for a in c]
q[0] = 1 - M(q)
assert M(q) == 1 and sum(q) > F(4, 5)
d = [F(1, 3), F(-1, 6)]
m = add(B(q), [-a for a in mul(d, q)])
r = mul(q, q)
G = add(mul(d, r), [-2*a for a in mul(q, B(q))],
        [-a for a in adj(r)])
H = add(G, [-M(G)])
L = m[0] + sum(min(a, 0) for a in m[1:])
N = 1417923157813867870
assert L == F(391788765657769, 1081080000000000) > F(9, 25)
assert 0 <= 10**21 * M(mul(H, H)) < 6
assert N < 10**19 * (1 + M(mul(q, G))/2) < N + 1
\end{verbatim}
\endgroup

\bibliographystyle{plain}
\bibliography{refs}

@article{Efron1965,
  author  = {Efron, Bradley},
  title   = {The convex hull of a random set of points},
  journal = {Biometrika},
  volume  = {52},
  number  = {3-4},
  pages   = {331--343},
  year    = {1965},
  doi     = {10.1093/biomet/52.3-4.331}
}

@misc{MarckertMorin,
  author        = {Marckert, Jean-Fran{\c{c}}ois and Morin, Ludovic},
  title         = {The {Sylvester} question in {$\mathbb{R}^d$}: convex sets with a flat floor},
  year          = {2026},
  howpublished  = {\href{https://arxiv.org/abs/2411.08456v2}{arXiv:2411.08456v2}},
  eprint        = {2411.08456v2},
  archivePrefix = {arXiv},
  primaryClass  = {math.CO}
}
\end{document}